\pdftrailerid{}
\documentclass[12pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype}
\usepackage[paperwidth=6.125in,paperheight=9.25in,hmargin=.8in,top=.8in,bottom=.9in]{geometry}
\usepackage{xcolor}
\definecolor{ink}{RGB}{20,73,88}
\usepackage[colorlinks,allcolors=ink,pdftitle={Geodesic rays of lines on a smooth quartic},pdfauthor={David Ganz}]{hyperref}
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{definition}
\newtheorem{ex}[thm]{Example}
\newcommand{\N}{\mathbb N}
\newcommand{\Q}{\mathbb Q}
\newcommand{\R}{\mathbb R}
\newcommand{\B}{\mathcal N}
\newcommand{\PP}{\mathbb P}
\newcommand{\restr}{\mathbin{\upharpoonright}}

\title{\bfseries Geodesic rays of lines on a smooth quartic\\[4pt]\large Analytic completeness, closed choice and ordinal ranks}
\author{David Ganz}
\date{}
\begin{document}
\maketitle
\begin{abstract}
On one smooth Fano quartic over the rationals the existence of a geodesic ray of real lines, tested along a plane conic, is complete analytic. At computably specified rational points the corresponding index set is $\Sigma^1_1$-complete for both rational and real rays. We identify the strong Weihrauch degree of finding a ray with closed choice on Baire space. At points without rays we realize every countably infinite ordinal as the rank of the tree of finite geodesics. The construction uses a closed bounded transition relation. It allows arbitrarily long finite choices while preventing an unfinished choice from producing an infinite simple chain.
\end{abstract}
\tableofcontents
\section{The metric and the results}

Let $V$ be a projective variety over a subfield of the reals and let $K$ denote either $\Q$ or $\R$ whenever the equations are defined there. Give $V(K)$ the graph metric in which two distinct points are adjacent if their join is a line contained in $V$. Distances across components are infinite. Even if $V$ is smooth and has a large supply of rational curves, this metric need have very little to do with the topology of the ambient projective space.

The question here concerns the view from a single vertex. Can one leave it along a line, change lines at a second point, and continue indefinitely without ever losing distance? More precisely, a ray based at $x$ is a sequence
\[
 x=x_0,\quad x_1,\quad x_2,\quad\ldots
 \qquad d_K(x_i,x_j)=j-i\quad(i<j).
\]
The lines $L_i=\langle x_i,x_{i+1}\rangle$ are uniquely determined. In a simple chain the points are pairwise distinct and $L_i\ne L_{i+1}$ at every turn, with no other metric requirement. This last convention excludes a sequence that spends its entire life on one line. Both definitions include all points on the lines as potential vertices. There is no auxiliary restriction on the allowable junctions.

\begin{thm}[Existence]\label{main}
There is a smooth Fano quartic $X/\Q$, with a smooth conic $p:\PP^1\to B\subset X$ defined and parametrized over $\Q$, for which the following hold.
\begin{enumerate}
\item The real parameters admitting rays are complete analytic under continuous reductions from Baire space.
\item On the sequence $p(2^{-e-2})$, $e\in\N$, existence is $\Sigma^1_1$-complete under computable many-one reductions. Real and rational existence agree everywhere on $B(\Q)$.
\item All these answers are unchanged on asking for an infinite simple chain. At some dyadic input a ray exists but even a real infinite simple chain cannot have a hyperarithmetic name.
\item Distinct points of $B(K)$ are at infinite distance. From each dyadic mark above there are geodesic segments of every finite length over both fields.
\end{enumerate}
The ambient dimension can be taken arbitrarily large.
\end{thm}

We use $\N=\{0,1,\ldots\}$. The first assertion concerns a subset of the ordinary compact conic. The second concerns a subset of the discrete natural numbers with a presentation by rational data. The two completeness notions should be kept separate. In particular a subset of a countable set of marks, considered just topologically, would be Borel.

\begin{thm}[Finding a ray]\label{search}
On the promise of existence the problem of producing a real ray from a real starting point has the strong Weihrauch degree of closed choice on Baire space. This holds on $B$ and on $X$. The same holds for simple chains. None of the four tasks admits a Borel selector, even relative to its domain.
\end{thm}

For a point without rays, order the finite geodesics from it by initial segment. Put rank zero at a terminal node and at any other node take the supremum of the ranks of its children each increased by one. We call the value at the length-zero geodesic the geodesic rank. It depends on the field.

\begin{thm}[Rank spectrum]\label{spectrum}
On the same $X$, every nonzero countable limit ordinal occurs on $B(\R)$, and every countably infinite ordinal occurs on $X(\R)$. Computable ordinals in these assertions can be attained at rational points simultaneously over the two fields. Conversely the ranks at rational starting points, when defined, are computable ordinals for either metric.
\end{thm}

\subsection{Where compactness fails}

The issue already appears for graphs of small descriptive complexity. In a finitely branching rooted tree of unbounded depth one can choose a child of unbounded depth and iterate. At infinite branching, depths can have infinite supremum without any child of unbounded depth. Replacing finite branching by compactness helps if successful finite tests are closed and their limits remain successful. Here equality of vertices, or agreement of consecutive lines, can arise in a limit. In the geodesic condition a new shortcut can also appear.

For a real projective variety there is a precise form of this observation. Work in products of real projective spaces, with their compact metric topology. For fixed $n$, the condition $d_\R(x,y)\le n$ is closed. Indeed one records at most $n$ lines in the compact Grassmannian, together with junctions, and projects the closed incidence conditions. Consecutive junctions may agree in this compact model, since stationary steps can be deleted. Include equality separately for points on no line. It follows that a proposed geodesic of positive length has closed incidence requirements and open requirements excluding shorter connections.

This explains the apparent paradox in Theorem~\ref{main}. The compact space in which one tries to take a limit contains sequences with collapsed distances. Our construction places just such a collapse at the boundary of each countable choice. One is free to choose a real number. Only a discrete list of positive choices can participate in a ray. Their limit can produce a finite circuit but cannot advance the computation. The boundary point remains present in the projective variety.

\subsection{Relation with earlier problems}

Martineau~\cite{mart} studied graphs of infinite diameter without geodesic rays, including Cayley graph examples, and the ordinal measure obtained from geodesic extensions. We use a rooted, one-sided rank and prescribe its value by moving the initial point on a fixed algebraic variety. No transitivity is imposed. A tree of decreasing finite strings can realize any countable rank as an abstract tree. The geometric problem is to control all additional lines, all points on those lines and all the different ways to realize a given edge.

The distinction between chains and curves matters even on the marked locus. Any two points of our conic are joined by that very conic, with a parametrization over their field. Direct $R$-equivalence thus gives a single class there. In contrast, even the equivalence relation generated by lines separates all its points. This direction differs from studying undecidability of rational-curve connectivity~\cite{curves}. We also distinguish the problem from prescribing a scheme of lines~\cite{lines}. We require specific intersections between lines and control only lines defined over the two ordered fields. The geometric Fano scheme need not be exhausted by these descriptions.

The passage from a tree to an infinite witness is classical in descriptive set theory~\cite{kechris,mosch}. For an arithmetic use of the method with entire functions see~\cite{whole}. In our setting no test for integrality inside a field is required. The natural number is identified by how many steps one can take before reaching a prescribed value. This identification relies essentially on the requirement that the path succeed, and does not cut out a discrete unbounded set by a single real semialgebraic condition.

\subsection{Plan of proof}

We give two levels of description of the machine. First we explain how to simulate the tree question with one occurrence of each successful child. Next we specify the finite changes that repeat each child and add a delay. The second machine is the one used for all three theorems. Its edge relation is compact over $\R$.

A quadratic encoding puts the two endpoints of each edge in fixed linear projections of one spherical witness. The witness itself becomes the middle vertex of a path with four edges. A quartic polynomial makes all these edges into actual lines. Its reduction at five proves smoothness, while an inequality on a mixed coefficient excludes all other kinds of lines over the reals. These arguments address different fields and use different properties of the coefficients.

The last parts follow the computation back out of the geometry. For existence, it suffices to recover a branch. For the choice problem this recovery must be uniform in a name for the output alone. For ranks one must additionally bound the length of every possible detour before the next choice, including detours available to finite geodesics that cannot occur on rays.

\section{A compact relation that chooses an integer}

We build a finite-dimensional compact space of states in a real cube with directed edges specified by a finite union of systems of polynomial equations and weak inequalities over $\mathbb Q$. Rational states and edges are interpreted by the same formulas. Edges may be traversed in either direction.

A naive loop choosing whether to stop at each step would also give an infinite path that never commits to a number. Use a choice state carrying all prior data $d$. It has an edge to a validation state $(d,r,t)$ for every $0\le r\le1$, with $t=r$. Validation states satisfy $0\le r\le t\le1$. While $t\le1/2$ allow the step
\[
 (d,r,t)\ \longrightarrow\ (d,r,2t).
\]
Only at $t=1$ allow transfer to a counting state with the saved value $r$ as a new counter. At $r=0$ the reachable validation state has only a self-loop besides its incoming edge. For $r>0$ the path can reach the transfer precisely for $r=2^{-j}$ with $j\in\mathbb N$. All other positive choices reach a dead end in finitely many steps. The transfer recovers its unique predecessor by reinstating $t=1$. A doubling step has its unique possible predecessor given by halving, and cannot enter a positive initial state $t=r$ since halving would violate $r\le t$. At $r=t=0$ ignore the self-loop when considering simple vertex paths.

In the counting state double the new counter while it is at most $1/2$, recording a unary symbol for each doubling. When the counter equals one, exit, appending a delimiter and clearing the counter. Thus precisely $j$ symbols are recorded. The count runs only after validation. The self-loop in validation records no history and pushes no symbols.

\subsection{A finite list of instructions}

Here are the register changes in detail. Use a fresh tag $V$ with two active registers $r,t$ for validation, a tag $C$ with one active register $q$ for counting and an exit $E$. All inactive registers equal zero. If $z$ encodes the word being built, write $P_i(z)$ for pushing symbol $i$, as defined in the next section. Suppress the ordinary update to the history register. In the following list only the first two entries omit that update.
\begin{align*}
 D &\longrightarrow V(r,r) &&(0\le r\le1),\\
 V(r,t)&\longrightarrow V(r,2t) &&(r\le t\le1/2),\\
 V(r,1)&\longrightarrow C(r),\\
 (C(q),z)&\longrightarrow(C(2q),P_1(z)) &&(q\le1/2),\\
 (C(1),z)&\longrightarrow(E,P_2(z)).
\end{align*}
All states also obey the stated lower and upper bounds on their coordinates. Thus $V(0,1)$ can transfer to $C(0)$ in the ambient relation. One must check that this possibility cannot corrupt the calculation. It does not suffice to say that choosing zero is a failed choice, because paths may traverse edges backwards.

\begin{lem}\label{validate}
After deletion of stationary edges, every validation state has at most one predecessor. In the forward orbit of a choice, the counting counter starts strictly positive. A path entering validation and then following forward nonstationary edges either terminates after finitely many steps or reaches the exit in finitely many steps. In the latter case the appended word in chronological order is $1^j2$ and $r=2^{-j}$.
\end{lem}
\begin{proof}
At $t=r>0$ a predecessor in validation would have $t/2<r$. At $t=r=0$ the only internal predecessor is stationary. When $t>r$ no initial choice edge ends there, and $t/2$ determines at most one predecessor. These alternatives also apply if the entry instruction imposes an additional condition on $r$. Registers not displayed are determined by the unchanged data and the fixed zero values.

From $(0,0)$ no nonstationary internal step is possible. Starting at $r>0$ the successive values are $2^i r$, so the first value above $1/2$ is reached after finitely many steps. The only way forward from there is equality to one. The second pass begins at the original $r$ and repeats just the successful doublings. This proves the assertions.
\end{proof}

For example, $3/16$ gives the list $3/16,3/8,3/4$ and no counter is modified during the test. The choice $1/8$ gives $1/8,1/4,1/2,1$, followed by three symbol pushes and a delimiter. The value $1$ transfers immediately and writes just a delimiter, so zero is represented as a legitimate natural number. The real choice $r=0$ has a different meaning.

\subsection{Why the two passes are needed}

If the symbol pushes took place in validation itself, the limiting choice $r=0$ would evolve forever on new stack codes. Removing this branch by imposing $r>0$ would destroy the closed description used to obtain a projective realization. The transfer at $t=1$ separates the time when the machine needs to certify positivity from the time when it writes the count. A related problem arises if one records even a single history symbol on each validation doubling. That operation also changes the state at the boundary. This is why we prove the predecessor bound here without any history update.

One can see the obstruction to compactness concretely. Take $r_j=2^{-j}$ and look at the first $h$ doublings for $j\ge h$. Every displayed coordinate of these validation states tends to zero as $j$ tends to infinity. The records outside these registers remain unchanged. The resulting limiting walk in the closed relation repeats the same vertex. Its finite approximants are long paths, but the walk has no positive-length simple subpath inside validation.

\section{Finite control, stacks and direction of travel}

Use finitely many control tags, stack registers and bounded real registers. Unused temporary registers are set to zero. Every ordinary step pushes its own instruction tag on a separate history stack. The only steps exempt from this rule are entry into validation and doubling inside validation. In particular the transfer to counting records its tag. Incoming steps to a validation state are exactly the two possibilities in Section 2.

A stack with symbols $1,\ldots,l$ has empty code zero. Push symbol $i$ by $z\mapsto(i+z)/b$ with integer $b>l+1$, on the interval $0\le z\le l/(b-1)$. The top-symbol ranges are disjoint closed intervals separated from zero. A pop has the affine inverse on the corresponding interval. The same implementation works for the history. Instructions are split according to any symbol read or removed and according to the old and new control tags. Thus the last history symbol specifies the instruction, and every ordinary step is injective on its domain with an explicit inverse. In particular, doubling has an inverse and a counter is cleared only at a specified value. Branches on empty stacks keep their empty code. Transfers into and within counting are distinguished by the history tag. These inverse statements hold even for real register values outside the finite stack encodings. No arbitrary register is erased.

Two ordinary stacks suffice to simulate a Turing tape by storing the two sides at the head, using blank symbols beyond either end. Additional tapes can be used to retain data and scratch work. Computations use individual push and pop steps, with symbols in finite control as needed. Scratch stacks may be emptied by recorded pops. Thus any fixed terminating algorithm on finite words can be run on valid codes. There is no edge into the initial control tag. Give each use of validation its own control tag for its choice instruction. All edge conditions use closed intervals, equalities and finitely many alternatives. After removal of self-loops every state has at most one incoming edge, even in the enlarged real state space. Consequently every finite simple path from an initial vertex follows the forward edges. Its component is a rooted tree. A directed cycle accessible from the root would give a second predecessor at its first vertex, or enter the root.

\subsection{Injectivity off the intended codes}

We spell out the simultaneous choice of the alphabets. Compile the ordinary program into a finite list of instructions, allowing separate instructions for the finitely many cases of a top-symbol test. Assign different history symbols to the resulting list. There is no test of this history in the forward program. Consequently the size of the list is independent of the history alphabet and one can choose its base last.

Let $H=l/(b-1)<1$. For a given symbol $i$, the range of its push on the whole stack interval is
\[
 I_i=[i/b,(i+H)/b].
\]
The gap between adjacent intervals has width $(1-H)/b$. The inverse is $z\mapsto bz-i$. If an arbitrary real number in $[0,H]$ belongs to none of the intervals and is nonzero, it simply cannot participate in a top-symbol test. We never test for membership in the set of finite words by a single condition.

For an ordinary step the target history determines a unique possible instruction and a unique previous history. A popped symbol is fixed by that instruction, so the old stack can be reconstructed by pushing the specified symbol onto the new stack. Conversely, a pushed symbol is removed by the affine inverse. This argument uses neither termination nor the representation by finite words. A test that assigns a constant to an unused register is inverted by setting the register to zero. A test that erases a register must specify its old value in terms of retained data. Doubling into a different register can equally be undone by halving. The bounded real transformations in the program below have precisely these properties.

\begin{lem}[Rooted component]\label{rooted}
Let the directed graph of all allowed states have indegree at most one after deletion of loops. If there is no edge entering $o$, then every simple path from $o$ in the underlying undirected graph goes forward. Its component after suppression of loops and duplicate edges is a tree.
\end{lem}
\begin{proof}
The first edge goes forward. On arrival along a forward edge, its source accounts for the only possible predecessor. Traversing the next edge against its direction would return to that source. This proves the first assertion by induction. In particular every vertex of the component is reachable by a directed simple path. Two such paths to the same vertex must agree by reading predecessors backwards, since neither can continue backwards past $o$. A cycle would give two distinct simple paths from $o$ by first reaching the cycle and going around in opposite directions.
\end{proof}

\subsection{Implementation of finite tests}

For clarity, represent a finite tape with its head at the first symbol of the right stack. The left stack has the nearest symbol on top. If the right stack is empty, a blank is supplied by finite control. Otherwise pop its first symbol and retain it in the instruction state. On a move to the right push the written symbol to the left. On a move to the left first push the written symbol to the right and then move the nearest left symbol to the right, using a blank when necessary. For no motion push the written symbol back onto the right. Blank symbols stored explicitly cause no ambiguity, since the pop cases have distinct history tags.

A subroutine can copy a finite word by reversing it onto a spare stack and restoring it while pushing a second copy. Emptiness is recognized by equality to zero. This implements an unbounded sequence of finite tape calculations with a fixed number of registers. Store the current accepted string separately and clear scratch words by popping them until empty. In all these uses the data on a reachable stack at a finite time are finite, whatever the initial real parameter was. Restoring a finite tape does not reset the history. In particular repeated visits to the same control tag need not repeat the state.

State space can now be taken to be a finite union of closed boxes with fixed coordinates and weak linear bounds such as $r\le t$. Rescale the tags to distinct rational values in $[0,1]$. Membership in a particular instruction uses only a closed guard and affine equations. Instructions that have no successor on a gap require no additional guard for a halt. The absence of an edge is already a halt. This ensures compactness over the reals without imposing any topological closure on the set of actually computed configurations.

\section{A single machine for two types of input}

Take the initial state vector to be $(u,0,\ldots,0)$ with $0\le u\le1$, control tag zero, and retain $u$ unchanged throughout. The same machine handles two disjoint closed intervals. We first describe the input routine in isolation, before moving it after the first choice in Section~\ref{actual}.

\par\smallskip\noindent For $0\le u\le1/4$, use the validation and counting procedure with fixed initial value $r=4u$, in its own control states. On $u=2^{-e-2}$ it produces the integer $e$. Use a fixed evaluator for a uniformly computable family of rooted trees $T_e$ on $\mathbb N$ with $\Sigma^1_1$-complete ill-foundedness set. One may take all primitive recursive tests on nonempty prefixes, adjoining the empty root, by Kleene's normal form. Include also a fixed computable tree with an infinite branch but no hyperarithmetic branch. See also \cite{whole} for another application of the tree method.
\par\smallskip\noindent For $1/2\le u\le1$, take $w=2u-1$ as an oracle. At the start of each finite query initialize a temporary register with $w$. On $[0,1/3]$ read bit zero and multiply the register by three. On $[2/3,1]$ read bit one and multiply by three then subtract two. In the gap stop. After reading the required prefix, undo the operations using bits saved on an ordinary stack, then clear the restored register subject to equality to $w$. Each instruction, including each restoration, has its own recorded tag. A Cantor point $w=\sum_{j\ge0}2b_j3^{-j-1}$ thus gives the bits of an arbitrary tree, using a fixed computable enumeration of all finite strings. Require the bits for all prefixes, including the empty one, to be one when testing a proposed nonempty node.

\subsection{Tree conventions}

Here and below a tree is a prefix-closed subset of $\N^{<\N}$, containing the empty string unless explicitly declared empty. For a general sequence of bits we always admit the empty root and admit a nonempty string if all the indicated prefix tests succeed. This convention gives no infinite branch when the bit of the empty string is zero. It does not require a preliminary infinite consistency check of the bits.

One may number finite strings by putting the empty string at zero and setting
\[
 c(\sigma^\frown n)=1+\pi(c(\sigma),n),\qquad
 \pi(i,j)=\tfrac12(i+j)(i+j+1)+j.
\]
The inverse at a positive integer recovers a strictly smaller previous code. Thus this is a bijection with a terminating inverse. A query of bit $k$ reads the first $k+1$ bits, records their order, and retains the last bit in finite control. In restoring the temporary register, the inverse of the read of bit $i$ is $v\mapsto (v+2i)/3$. Reversing the finite list of bits restores $w$ exactly. A separate tag distinguishes this phase from reading, and ordinary history records each step.

For a Cantor parameter the tail after $k$ bits contributes at most $3^{-k}$ to $w$. In particular a leading zero permits equality to $1/3$, and a leading one permits equality to $2/3$. These endpoints call for different instructions and are separated. No arbitrary choice of a ternary expansion is involved. For parameters outside the Cantor set a requested bit can fail to be available. The computation then has no continuation. An infinite successful path uses only the bits whose extraction it actually completes.

\subsection{Computable indices}

On the left interval, decode $4u$ using a distinct validation procedure in which the entry edge fixes its choice. There is no loop of arbitrary trial inputs for this purpose. At $u=0$ this procedure stops after deletion of the stationary edge. For the dyadic parameters, the output in unary is exactly $e$. A single interpreter can evaluate any supplied primitive recursive expression on a finite string code. Parse a finite syntax tree, interpreting malformed inputs as the constantly false test. Composition evaluates a finite list of subexpressions. Primitive recursion iterates an already interpreted subexpression for a finite specified number of steps. Structural induction, with a secondary induction on this number, proves termination on every valid input. There is no need for the uniform interpreter itself to be primitive recursive.

In this preliminary version there are no outgoing steps in the intervening open interval. Once initialized, repeatedly choose a natural number as in Section 2, append it to the current node and test membership. Stop on failure. All checks finish or halt on the reachable states. In particular, each query uses only finitely many bits. Thus an infinite simple path is equivalent to a branch on either type of valid input. For a rational initial state any infinite simple path has only rational state coordinates, since every successful choice is dyadic and the other instructions preserve rationality. Even when a tree has no branch, the first free choice can take arbitrarily long to validate. Every such initial segment is geodesic in the rooted tree.

\section{The machine used on the quartic}\label{actual}

We make three changes before fixing the equations.

\begin{enumerate}
\item Put the first free choice at the initial state. Save its result and run the interval initialization just described afterwards. If the parameter belongs to the open gap, there is no initialization step. A failed initialization ends that path. A successful initialization never needs to be repeated on that path.
\item Interpret every free count $j$ as $\pi(n,l)$, propose $n$ as the next tree digit and discard $l$ by recorded operations. Retain a copy of the prefix and test the extension. On success return to a choice with a separate noninitial control tag. Give the initial and recurrent choices distinct validation routines. The fixed input decoder for $4u$ continues to interpret the raw count as $e$.
\item Include a disjoint copy with nonzero tags, with deterministic preparation before its first choice. In this copy use a fresh starting tag and an extra register $d$. Move to a running tag carrying $d$, double with an ordinary history update when $0\le d\le1/2$, and transfer to the copy of the first choice when $d=1$, clearing the known value. The initial tag of this preparation has no incoming edge. We shall use only inputs $d=2^{-m}$. The copy retains its history on entry to the first choice.
\end{enumerate}

For the first machine the initial tag is zero. The data other than $u$ are then zero by the state restrictions. Require $0\le u\le1$ everywhere. In the disjoint copy the tag of the first choice receives an ordinary edge, with the target history determining the transfer. No unrecorded edge can enter it. More generally, the only targets of unrecorded instructions in either machine are validation states. The case analysis in Lemma~\ref{validate} therefore continues to prove the global predecessor assertion.

\begin{prop}[Paths of the final machine]\label{paths}
At a dyadic input the infinite simple paths from the root project onto the branches of $T_e$. At a Cantor input they project onto the branches of the indicated tree. In both cases every branch lifts to a path with any chosen sequence of auxiliary integers $l$. At any rational input of the first machine every infinite simple path in the real state graph consists of rational states.
\end{prop}
\begin{proof}
Use Lemma~\ref{rooted}. Between successive free choices all activity is deterministic once $r$ is fixed, apart from stationary loops, and it either stops or finishes in finite time. This follows from Lemma~\ref{validate}, termination of the evaluator, and finiteness of each oracle query. Thus every infinite simple path completes infinitely many free choices. Its successive proposed digits pass the membership tests. Conversely if $n$ is the next digit of a branch, choose
\[
 r=2^{-\pi(n,l)}.
\]
Validation and counting terminate successfully. The branch assumption guarantees the finite test, so induction constructs a forward walk. It cannot repeat a vertex because any first repetition would violate uniqueness of the predecessor or the absence of a predecessor at the root.

The only unconstrained real assignments along such paths are the choices of $r$. All of these are dyadic on an infinite successful path. Every operation starting from rational data is then rational, including extraction and restoration of oracle digits whenever performed.
\end{proof}

A useful quantitative fact is that for a fixed successful child $n$, the numbers of transitions to that child are unbounded as $l$ varies. In contrast, after fixing $r$ the number to the next free choice or halt has a finite bound depending on the reached configuration and $r$. The two quantifiers in this observation will be used in opposite directions in the rank calculation.

The unsuccessful choices $3/2^{j+2}$ leave validation at a final value $3/4$ with no possible transfer. Their finite lengths are unbounded independently of the input. They are available over both fields. Hence even the root of an empty tree exhibits arbitrarily long simple paths. There is no appeal to a lower bound on the running time of the interpreter.

\section{From closed transitions to equations on spheres}

For a state vector $v$ use the rational unit vector
\[
 A(v)=\left(\frac{1-\|v\|^2}{1+\|v\|^2},\frac{2v}{1+\|v\|^2}\right).
\]
The map is injective. The transitions have an exact encoding over either $\mathbb Q$ or $\mathbb R$ by unit vectors $z$ satisfying affine quadratic equations, with first coordinate a fixed nonzero rational $\kappa$. Two fixed rational linear maps $S,T$ send each such witness to the two unit vectors encoding its endpoints. We give the details because a compactification could otherwise add transitions.

Take a finite list of variables for an edge and the two unit endpoint vectors, with the displayed map enforced by clearing its positive denominators. Use zero-one selectors summing to one, multiplying each equality or weak inequality by its selector. Replace each polynomial inequality $f\ge0$ by $f=\sum_{i=1}^4 d_i^2$. This is exact also over $\mathbb Q$ by clearing a squared denominator and applying the four-square theorem. Use auxiliary variables for successive products, so all equations have degree at most two. All required coordinates are bounded by fixed rational constants, using the original cube, the unit vectors, and bounds on polynomials on the cube. Choose a small rational scaling factor so the scaled vector has squared norm at most $1/4$. Prepend $\kappa=1/2$ and use four further coordinates to fill the remaining squared norm to one. Again four squares suffice. The equations on the unscaled variables can be written on these coordinates, and extracting the two endpoint blocks and undoing the scaling gives $S,T$. All original cube constraints are included. Conversely every permitted witness gives an actual transition, even on the boundary.

\subsection{Exactness and size of the witness}

We record three details about this encoding. First, the sphere equation for the witness belongs to the list of quadratic equations. This will matter when we introduce two candidate copies of the witness whose norms are initially constrained only in combination.

Second, explicit bounds can be obtained without deciding any real feasibility problem. For the coordinates $v_i$ of a state take the bound one. Each entry of $A(v)$ also has absolute value at most one. For instance
\[
 1+\|v\|^2-2|v_i|=(1-|v_i|)^2+\sum_{j\ne i}v_j^2.
\]
For each polynomial on these variables and the selectors take the sum of absolute coefficients as a bound. If a nonnegative rational $a/b$ with $a\ge0$ and $b>0$ is to be represented, write $ab$ as a sum of four integer squares by Lagrange's theorem and divide the four integers by $b$. Each resulting absolute value is at most $\sqrt{a/b}$. A common integral bound is obtained by increasing the polynomial bound by one and rounding up. Assign bounds to all later variables in the order of the arithmetic operations, using sums and products of the earlier bounds.

With $m$ coordinates before padding and a common bound $H\ge1$, the rational factor
\[
 \rho=\frac{1}{2(m+1)H}
\]
works. The remaining norm to be filled is at least $1/2$. When an inequality is inactive, its left side after selection is zero, and its four square variables must all vanish. No divisions by selector variables enter the construction.

Third, there is no need to project a general semialgebraic set and then find rational points in the projection fibres. All the lifts are explicit. For a known rational transition find the first applicable instruction by checking the finitely many guards. Compute both stereographic images, use that instruction as the selected one and choose integer square representations by bounded search. This gives a rational $z$. On the other hand, given a witness, undo the common scaling and read a selector equal to one. The equations for every successive product force its intended value. The selected constraints therefore hold, and
\[
 v=\frac{A(v)_{\mathrm{tail}}}{1+A(v)_0}
\]
recovers the actual endpoint in each block. The denominator equals $2/(1+\|v\|^2)$ and is bounded below on the whole cube. These checks show that an endpoint at the omitted pole of the sphere cannot arise in a transition.

\begin{lem}[Continuous lift along one instruction]\label{lift}
For each fixed instruction, real transitions obeying its guards admit a continuous choice of a spherical witness. One can make this choice computably from the endpoint names and the instruction.
\end{lem}
\begin{proof}
Choose its selector, use $(\sqrt f,0,0,0)$ for each selected nonnegative polynomial value $f$, and fill the final norm by the same convention. The square root is continuous, including at zero, and computable on the nonnegative half-line. For example, an interval of width $2^{-2k}$ intersected with that half-line has image of width at most $2^{-k}$. All other operations are the specified rational operations and bounded arithmetic circuit evaluations.
\end{proof}

Continuity here is relative to the piece of the relation on which the instruction is supplied. There is no assertion of a continuous choice of an applicable instruction on an arbitrary union of closed sets. Nor need this real choice preserve rationality. In the effective rational construction the integer search takes its place.

\section{From witnesses to all the lines of a smooth quartic}

We first realize a bipartite incidence relation on a pair of unit spheres.

Take $(a,b)$ on the left unit sphere. Write the right unit vector as $((3/5)z,(4/5)z')$. The block $b$ has the size of $z$. Write $\lambda=b_0/\kappa$ and impose
\[
 b=\lambda z,\qquad b\wedge z'=0,\qquad
 a=(1-\lambda)((S+T)z+(S-T)z')/2.
\]
For every witness equation $Q(z)=0$ impose $\lambda Q(z)=0$, replacing $\lambda z_i z_j$ with $b_i z_j$. These constraints are affine in each of the two vectors separately.

A right vertex has at most one left neighbour with $\lambda=0$. It has $b=0$ and $a$ determined. If there is a neighbour with $\lambda\ne0$, then $z$ is a valid unit witness, $z'=\pm z$ by the wedge equation and the right norm, and $a$ equals $1-\lambda$ times one of the two unit endpoints. The left norm gives $(1-\lambda)^2+\lambda^2=1$, so $\lambda=1$. Thus each witness contributes a four-edge path
\[
 (Sz,0),\, ((3/5)z,(4/5)z),\quad (0,z),\,
 ((3/5)z,-(4/5)z),\quad (Tz,0).
\]
Its interior vertices are private. Any remaining right neighbours of states are leaves. A self-loop contributes a finite circuit returning to the same state.

\subsection{Checking the incidence alternatives}

Write $R(z,h)$ for the right vector $(3z/5,4h/5)$. Its norm condition reads
\[
 9\|z\|^2+16\|h\|^2=25.
\]
The exterior product equation abbreviates all scalar equations $b_i h_j=b_j h_i$. If $\lambda\ne0$, the substitutions in the quadratic equations become identities because $b_i=\lambda z_i$. The sphere equation among them gives $\|z\|=1$. Hence $\|h\|=1$ as well. Since $z_0=\kappa$, dependence is unambiguous and $h=\pm z$. Substitution in the equation for $a$ gives the two advertised possibilities. The norm computation leaves just $\lambda=1$ in this case.

Conversely, with $b=0$ every modified quadratic equation vanishes identically, including the modified constant terms. The only candidate is the displayed linear combination of $z$ and $h$ for $a$. If its norm is wrong there is no such neighbour. If its norm is right there is a unique such neighbour. In particular a right vector without a middle neighbour cannot connect two different left states.

There is a possible ambiguity worth excluding explicitly. Could a middle vertex be common to different witnesses? At such a vertex $b=z$, so the full witness is determined. Its right neighbours are then exactly $R(z,z)$ and $R(z,-z)$. A right neighbour of this type also determines the witness, and the signs are distinct because its norm is one. Thus the three interior vertices cannot be used to change from one witness to another. When the endpoints agree we get a circuit with three private internal vertices. When there are many witnesses of the same transition we get parallel paths, all of length four.

\section{A smooth ambient equation}\label{ambient}

We now distinguish affine coordinates of the two unit spheres from the projective coordinates of the ambient hypersurface. Each affine-bilinear constraint has the form
\[
 c_0+\ell(x)+m(y)+H(x,y)=0,
\]
where $\ell,m$ are linear and $H$ is bilinear. Its homogeneous version is
\[
 c_0st+t\ell(x)+s m(y)+H(x,y)=0.
\]
These equations will be imposed on the pair of endpoints by a coefficient of the quartic restricted to a line. We do not require the entire hypersurface to satisfy the bilinear equations. In particular the ambient equation is a single polynomial even when there are many instructions.

For completeness write $x,y$ for the left and right vectors enlarged by extra blocks, respectively. Pad each extra block to at least the length of its original block. Add the individual equations setting each extra coordinate to zero. Homogenize all constraints to bidegree $(1,1)$ in $(s,x),(t,y)$, clearing denominators, and call the resulting bilinear list $L$. For $x=(c,u')$ with extra block $u'$ put
\[
 P(x)=\|x\|^4+5^{-4}\left(\sum_i u'_i c_i^3+\sum_j (u'_j)^4\right)
\]
and use the identical formula for $Q(y)$. With $M\ge1$ an integer bounding the sum of absolute coefficients of $L$, take $\varepsilon=5/(1+10M)^2$. The quartic is
\[
 P(x)+Q(y)+\tfrac12(s^2\|x\|^2+t^2\|y\|^2)
 +\varepsilon\|L((s,x),(t,y))\|^2=\tfrac32(s^4+t^4).
\]
It is geometrically smooth. After replacing $x,y$ by $5x,5y$, reduction at five leaves the two disjoint perturbation forms and the pure fourth powers of $s,t$ with nonzero coefficients. The derivatives $3u'_i c_i^2$ and $c_i^3+4(u'_i)^3$ force both entries to vanish, and all other coordinates are forced zero as well. Properness of the projective singular locus then gives smoothness in characteristic zero. The dimension can be made arbitrarily large by padding, so adjunction gives the Fano property.

Each pure block form exceeds or equals half the fourth power of its norm. Its mixed coefficient on $sA+tB$ is nonnegative, since the norm contributes at least $2\|A\|^2\|B\|^2$ and the signed perturbation costs at most $6\|A\|^2\|B\|^2/625$ by expansion and Cauchy--Schwarz. Hence $s,t$ are independent on every real line, as their common zero locus has no real point. Write $x=sA+tB$, $y=sC+tD$. Endpoint estimates give $\|A\|,\|D\|\le2$. In the mixed coefficient of $\|L\|^2$ the only possibly negative term is
\[
 2\langle L((1,A),(0,C)),L((0,B),(1,D))\rangle
 \ \ge\ -10M^2\|B\|\|C\|.
\]
Thus the full coefficient of $s^2t^2$ on the left is at least
\[
 (1/2-5\varepsilon M^2)(\|B\|^2+\|C\|^2).
\]
It must vanish, forcing $B=C=0$. The remaining mixed coefficient forces all constraints at the endpoints. Their extra blocks are zero and their norms one by the pure coefficients. The converse is immediate by substitution. The lines over either field are therefore exactly the straight joins for the bipartite graph just described. The two coordinate blocks are disjoint, so distinct such lines meet only at common endpoints.

\subsection{Smoothness over an algebraic closure}

Here are the integrality details for the reduction. Denote by $F$ the left side minus the right side of the quartic equation. In the polynomial
\[
 \widetilde F=F(s,5x,t,5y)
\]
the coefficients are in the local ring $\mathbb Z_{(5)}$. The norm fourth powers acquire a factor $5^4$, and the terms with squares of $s$ or $t$ acquire $5^2$. The coefficient $\varepsilon$ is divisible by five in this local ring, even for the terms of $L$ proportional to $st$. Write the extra blocks as $u,v$ and the old blocks as $c,d$. The reduction is
\begin{multline*}
 \sum_i u_i c_i^3+\sum_j u_j^4
 +\sum_i v_i d_i^3+\sum_j v_j^4\\
 -\tfrac32(s^4+t^4).
\end{multline*}
All derivatives are taken over an algebraic closure of the residue field. At a simultaneous zero, the derivative in $c_i$ says $u_i=0$ or $c_i=0$. In either case the derivative in $u_i$ forces the other to be zero. Unpaired extra entries vanish by their own derivatives. This uses that both three and four are units. The $s,t$ derivatives have coefficient $-6$, also a unit. Thus no projective point survives.

The common zero locus of $\widetilde F$ and its partial derivatives is projective over the local base. Its image is closed by properness~\cite{hart}. If a geometric generic point existed, this image would contain the generic point and hence the closed point. The coordinate scaling is invertible in characteristic zero. This proves geometric smoothness for $F$ itself, with no assertion of good reduction for the original unscaled expression.

In $\PP^N$ with $N\ge4$ a smooth quartic has anticanonical bundle $\mathcal O_X(N-3)$ by the conormal sequence. It is geometrically integral, since two positive-degree factors would meet in projective space and give a singular point, and a repeated factor would do the same. The extra blocks may be increased by any finite number of coordinates, adding the corresponding vanishing constraints and recalculating $M$. The argument applies in each dimension so obtained.

\subsection{The mixed coefficient in detail}

For a vector $Z$ write $Z_c,Z_u$ for its two parts. The absolute value of $\sum u_i c_i^3$ is bounded by $\|u\|\|c\|^3$ by Cauchy--Schwarz and $\sum c_i^6\le(\sum c_i^2)^3$. This proves the pure lower bound used above. On $sA+tB$ the signed contribution of this sum to the mixed coefficient is
\[
 3\sum_i\left(A_{u,i}A_{c,i} B_{c,i}^2
        +B_{u,i}B_{c,i} A_{c,i}^2\right).
\]
Bound the first sum by $\|B\|^2\|A_u\|\|A_c\|$ and the second by its counterpart. The extra fourth powers have nonnegative mixed terms. The unperturbed coefficient is
\[
 2\|A\|^2\|B\|^2+4\langle A,B\rangle^2.
\]
This proves nonnegativity uniformly in dimension. The second block uses $C,D$ in place of $A,B$.

To see that there is no missing chart, a projective point with $s=t=0$ would require the sum of the two pure forms and a nonnegative term to vanish. Thus both vectors would be zero. On a real two-dimensional vector subspace representing a line, projection to $(s,t)$ has trivial kernel and so is bijective. This also gives the asserted coordinates over $\Q$ for a rational line by linear algebra over its field.

At $(s,t)=(1,0)$ the inequality $\|A\|^4/2\le3/2$ gives $\|A\|\le2$. Similarly $\|D\|\le2$. Regard $L$ as a vector-valued bilinear map. Its coefficient bound gives
\[
 \|L(U,V)\|\le M\|U\|\|V\|
\]
by bounding each monomial and summing the absolute values over all output coordinates. Put $U=(1,A)$, $U'=(0,B)$, $V=(0,C)$ and $V'=(1,D)$. The three coefficients before squaring are
\[
 L(U,V),\quad L(U,V')+L(U',V),\quad L(U',V').
\]
Consequently the mixed term of the square is bounded below by $-2M^2\|U\|\|V'\|\|U'\|\|V\|$. Here $\|U\|\|V'\|\le5$. Since
\[
 5\varepsilon M^2=\frac{25M^2}{(1+10M)^2}<\tfrac14,
\]
the strict margin in the previous argument persists independently of the size of the list.

Once $B=C=0$, the mixed coefficient is exactly $\varepsilon\|L(U,V')\|^2$. Its vanishing kills all extra coordinates by the homogenized constraints. For either surviving vector, its squared norm $h$ satisfies
\[
 h^2+\tfrac12h-\tfrac32=(h-1)(h+3/2)=0.
\]
The negative root is impossible. Conversely unit vectors with the required incidence make every coefficient vanish, including the two odd mixed powers.

\begin{cor}[Junctions]\label{junction}
On the quartic over either field, a point interior to a joining line, meaning away from its two distinguished endpoints, is on exactly one line over that field.
\end{cor}
\begin{proof}
At such a point both $s,t$ are nonzero. Dividing the first block by $s$ and the second by $t$ recovers the two endpoints. They determine the line uniquely.
\end{proof}

\section{Reading the rays}

The initial states lie on the conic $p(u)$ in the left chart with $s=1$ and $a=A((u,0,\ldots,0))$, all other coordinates zero. Homogenizing the three varying coordinates gives the standard parametrization by $[v^2+u^2:v^2-u^2:2uv]$. The conic is contained in $X$ by the unit norm condition. Its extra points outside the allowed initial interval cannot participate in a transition, since every noninitial control tag is nonzero and the limiting point of the parametrization at infinity is outside the stereographic image.

Any chain between state vertices can be shortened to a graph walk of no greater length by removing consecutive repetitions of a line. Every remaining junction lies at an endpoint. Thus distance between states is four times their distance in the transition graph. In particular distinct initial states are disconnected, also directly from the preserved input register.

An infinite simple chain starting at a root cannot use leaves or return circuits. It must traverse entire four-edge paths, and the resulting states give an infinite simple path in the rooted tree. Conversely choose one witness for each step of such a path. The chain is geodesic since a shortcut between intermediate vertices would shorten a segment between state vertices. This works for arbitrarily long finite validation paths as well. Rational witnesses exist at each step of an infinite state path from a rational input. At the Kleene input a hyperarithmetic chain would give a hyperarithmetic branch. Read every fourth vertex, invert the state parametrization, and decode the control tags in their fixed finite separated set. Count the unary steps at each successful free choice, projecting the decoded pair to its first coordinate. This works from fast Cauchy names of real coordinates by terminating searches along the chain.

\subsection{Distances and the marked plane}

More explicitly, write $[v:u]$ for the parameter of the conic. Its three projective coordinates in the left block are
\[
 s=v^2+u^2,\qquad a_0=v^2-u^2,\qquad a_1=2uv.
\]
Here $a$ in homogeneous coordinates denotes the numerator before division by $s$. This is an invertible linear recombination of the quadratic Veronese coordinates. In the plane the equation is $a_0^2+a_1^2=s^2$. Substitution gives the quartic identity even at geometric points where $s=0$. The notation $p(u)$ elsewhere means $v=1$. At $v=0$ the affine sphere point is the omitted pole. Elsewhere the inverse on the affine parameter chart is $u=a_1/(s+a_0)$, so a rational point corresponds to a rational parameter or the pole.

A left point with $b=0$ can lie on lines corresponding to right leaves, even when it codes no machine state. By Corollary~\ref{junction} no such leaf line leads farther in a simple chain. The only way to leave a left point with $b=0$ and reach a different such point is to traverse a path of a valid witness. Neither endpoint of a transition can belong to the extra portion of the marked conic. This proves the disconnection assertion there too.

\begin{lem}[Distance scaling]\label{distance}
For distinct states $v,w$ of the machine over $K$, let $x_v,x_w$ denote the corresponding left vertices. Then
\[
 d_K(x_v,x_w)=4\,d_{\rm state}(v,w),
\]
where the right side uses the undirected transition graph over $K$.
\end{lem}
\begin{proof}
Each step can be lifted over its field, so any finite state walk gives the upper bound. Conversely choose a shortest joining chain if one exists. No two successive lines agree, and no vertex repeats. An interior junction of the chain therefore has to be a distinguished endpoint of each of its two lines. This holds at the beginning and end as well since the prescribed points are left vertices. Each traversed line is used from one endpoint to the other. A right leaf cannot be an intermediate vertex. At a right nonleaf or a middle vertex, the next edge is forced by the prohibition against returning on the same line. Consequently the chain splits into four-edge pieces between encoded states, proving the opposite inequality.
\end{proof}

This proof also shows that every finite forward simple state path from the root lifts to a geodesic. Any shortening of a subpath, including a subpath between two interior vertices of different four-edge pieces, gives a shortening between the original state endpoints. The first-choice convention in Section~\ref{actual} supplies arbitrarily long such paths before even a failed input initialization. Taking initial segments realizes each finite length, including lengths not divisible by four.

For an infinite simple chain every junction is intermediate and every four-edge piece is completed. Stationary edges are excluded by the requirement that vertices be distinct. The resulting path of states cannot take two different copies of the same transition in opposite directions, since that would repeat the state. Lemma~\ref{rooted} forces its direction. In particular every infinite simple chain from a mark is already geodesic. This assertion is local to the marked components.

For the real lower bound, represent any analytic subset of Baire space as the projection of paths through a tree on pairs of finite strings of equal length. Taking the section of this tree along the input is continuous in the bits of the resulting tree. Membership means exactly that this section has an infinite branch. The Cantor coding followed by $u=(1+w)/2$ and $p$ is continuous. For the effective lower bound use the dyadic marks.

Finally, for each fixed $n$ the relation of real line distance at most $n$ is semialgebraic by real quantifier elimination, since line containment is given by finitely many coefficient equations. Thus geodesic and simple-chain conditions on sequences are Borel and their projections are analytic. For a rational input the tests on real sequences are arithmetical in their Cauchy names by effective quantifier elimination. For rational chains one can just quantify sequences of rational codes, with absence of shortcuts arithmetical as well. This proves the upper bounds.

\section{The two completeness arguments}\label{complete}

We give details of the normal forms and of the uniformity in these reductions. Write $\B=\N^\N$ with the product of the discrete topologies. For a tree $T$ let
\[
 [T]=\{y\in\B:(\forall k)\ y\restr k\in T\}.
\]
The space of trees can be viewed as a closed subset of the product of one copy of $\{0,1\}$ for each string, using characteristic functions. We say a tree is ill-founded when $[T]\ne\varnothing$.

\subsection{Continuous reductions}

Use the classical closed-projection characterization of analytic sets~\cite{kechris}. Given analytic $A\subseteq\B$, choose a closed $F\subseteq\B\times\B$ projecting onto it. For each $x$ put a nonempty $\sigma$ in $T_x$ if the product cylinder
\[
 [x\restr |\sigma|]\times[\sigma]
\]
meets $F$, where brackets on strings denote basic cylinders. Adjoin the empty root. Each individual membership decision depends only on the displayed prefix of $x$, so $x\mapsto T_x$ is continuous. This is a topological reduction. It needs no algorithm deciding which cylinders meet $F$.

If $y$ is a branch, every equal-length product cylinder about $(x,y)$ meets $F$. These cylinders form a neighbourhood basis, and $F$ is closed, so $(x,y)\in F$. The converse follows by using this pair itself in every cylinder. Feeding $T_x$ to the Cantor input gives
\[
 x\in A\quad\Longleftrightarrow\quad
 p\big((1+w(T_x))/2\big)\text{ admits a ray}.
\]
All arrows in this reduction are continuous by the ternary tail bound. The existence of analytic non-Borel sets~\cite{kechris} therefore excludes Borelness of the viable subset of the real conic.

\subsection{Effective reductions}

An effective analytic predicate on an integer $i$ has the form
\[
 (\exists y\in\B)\ \theta(i,y),
\]
with $\theta$ arithmetical. To see the tree convention concretely, put the number quantifiers in prenex form. Replace each existential number by the value of a function of the preceding universal numbers. In the forward direction choose the least satisfactory witness at each tuple wherever the remaining quantified assertion is true. Conversely these functions provide the witnesses for the original formula. Bundle them and $y$ into one sequence $z$. The resulting condition says that a terminating oracle test with oracle $z$ accepts every finite tuple of universal inputs.

Define a tree on strings $\sigma$ by simulating the first $|\sigma|$ tuple tests for $|\sigma|$ steps with partial oracle $\sigma$. Suspend a simulation as soon as it asks for an unavailable coordinate. Reject the string precisely if a completed simulation has rejected. Rejection persists under extension. A genuine failure for a full oracle is detected at finite length because the rejecting computation uses finite time and finitely many coordinates. The bounded simulation is primitive recursive in the string code and the integer parameter for a fixed program, using a coding of finite configurations by integers. Substituting $i$ in this expression gives the required index effectively.

This proves hardness for the fixed interpreter, including the prefix convention. For the additional assertion about inaccessible solutions use the classical Kleene tree theorem~\cite{sacks,mosch}. It supplies a recursive tree on natural numbers with a path but no hyperarithmetic path. If its test is recursive rather than primitive recursive, append to each digit the exact number of steps for the decider to accept the prefix through that digit. A bounded verification of the whole finite list of times is primitive recursive. The underlying branch is recovered by coordinate projection, and each successful prefix has a unique correct list of times. In particular the transformed tree still has no hyperarithmetic branch.

At the dyadic mark for such an index, a name for any infinite simple chain computes a branch as described above. More explicitly, retain the count only at free validation exits, decode $\pi^{-1}$ and keep its first coordinate. Initialization counts have their own control tags and are skipped. Reading the next output digit requires an unbounded but terminating search along that individual chain. Hyperarithmetic sequences are closed under Turing computation, giving the contradiction.

\subsection{Checking the upper bounds}

A rational line can be coded by a pair of independent rational vectors. Containment in $V$ is decided by substituting a general linear combination into each homogeneous equation and checking coefficients. Given a code for a sequence of rational points and lines, all incidences are arithmetic. A violation of the geodesic condition can also be witnessed by a finite list of rational codes for a shorter chain. Quantifying over these lists uses only number quantifiers. Thus one existential sequence suffices.

For real inputs, finite distance tests are semialgebraic by quantifier elimination~\cite{bpr}. With rational equations, the elimination procedure is effective. On a Cauchy name the strict sign of a nonzero polynomial is eventually certified by rational interval arithmetic. Equality is the absence of a certification of either strict sign. Finite Boolean combinations and the quantification over indices of the ray use only arithmetic operations and number quantifiers on names. The fixed quartic can be built by finite operations on an interpreter program, so no real constant of unknown computability enters this upper bound. Together these arguments prove Theorem~\ref{main}.

\section{Uniform production of a ray}

\subsection{Conventions}

Closed choice on Baire space takes an enumeration of basic open cylinders covering exactly the complement of a nonempty closed subset of $\mathbb N^\mathbb N$, and returns any element of that subset. A strong Weihrauch reduction computes an instance of the target problem from the input, then converts any answer to a solution using just the answer. Both computations act on names. See Brattka, de Brecht and Pauly on closed choice~\cite{choice}.

Use fast Cauchy names of the entries of an orthogonal projection matrix to represent a real projective point or a projective line. These are respectively rank-one and rank-two symmetric idempotents. Ranks here are traces. Use sequences of the point and line names for the output. A ray requires distance $j-i$ between vertices of indices $i<j$. For a simple chain require distinct vertices and distinct consecutive lines. Each joining line contains its two indicated endpoints and lies on the variety.

\subsection{Upper bound}

All local incidence tests are polynomial. In particular a homogeneous polynomial $f$ vanishes along the line represented by $L$ just when all coefficients of $f(Lz)$ vanish. For a given $k$, distance at most $k$ is expressed by equality or a finite disjunction of formulas for the existence of at most $k$ lines with junctions. Real quantifier elimination gives an effective semialgebraic test. Thus a sequence is valid precisely when it passes a computable list of finite semialgebraic tests and begins at the given point. To test the metric condition we already have the proposed consecutive lines, so it suffices to rule out all shorter chains between each pair.

Encode possible output names together with auxiliary integers as elements of Baire space. For each test use disjunctive normal form, recording a chosen disjunct and replacing each strict inequality $h>0$ in it by $h\ge 2^{-n}$ with a recorded natural $n$. Equalities and weak inequalities require no margin. Name each coordinate by rational approximants with successive differences at most $2^{-j-1}$ at step $j$, which give an effective tail bound.

The valid augmented names form a closed set with an effectively enumerable open complement relative to the supplied input. A failed Cauchy bound, bad disjunct code, strict violation of a weak inequality or nonzero difference in an equality is detected by a finite prefix, using interval estimates on polynomials. This includes comparison with the given initial point. Dovetail the finite tests over prefixes. Every solution admits such a name, so the promise ensures nonemptiness. Closed choice supplies a name from which simply dropping the extra integers gives the required output.

\subsection{Lower bound}

Given an enumeration of forbidden cylinders, with blanks allowed, form a tree $T$ by retaining a string $\sigma$ if none of the first $|\sigma|$ entries forbids a prefix of $\sigma$. It is prefix closed and its branches are exactly the allowed sequences. Its membership bits $b_j$ in the fixed string enumeration are computable from the input. Form
\[
 w=\sum_{j\ge0}2b_j3^{-j-1},\qquad u=(1+w)/2.
\]
This map to the marked point $p(u)$ is computable by the geometric tail bound and the rational parametrization of the conic.

Recall why the decoding is uniform. In the quartic construction any simple chain from this mark passes through a state every four lines. Each such state in the affine chart is a stereographic encoding of a bounded vector of registers with a control coordinate in a fixed finite set. Division by the nonzero chart coordinate, followed by inverse stereographic projection, is computable on these states. For example, if $P$ is the point projector and the chart coordinate is $s$, the affine coordinates are the entries $P_{js}/P_{ss}$. The separated control tags are then computably readable. Every successful free choice is validated by doubling a saved dyadic number until one is reached. The separate counting phase records the chosen integer by that many doublings. Every infinite simple chain completes infinitely many such phases, and the prefix tests use precisely the input tree encoded in $w$.

Skip the fixed input routine and read each completed free count in turn from the control tags. Discard the second coordinate of the decoded pair in the repeated-child version. This yields a branch of $T$ from the output alone. A branch always provides a geodesic ray by the construction, so the promised instances map to promised instances. The same decoding works for simple chains and uses only the fixed conic inputs even when the geometric problem accepts arbitrary starting points.

\subsection{Absence of Borel selection}

The viable subset of the conic is complete analytic, hence non-Borel. The set of valid pairs of starting points and outputs is Borel by the countable semialgebraic tests above. A relatively Borel selector on the viable subset would extend to a Borel function on the entire conic into the ambient sequence space. Indeed, for each bounded real output coordinate approximate the function on its domain by dyadic step functions, extending each finite Borel partition to the whole conic by choosing Borel representatives and disjointifying. Use the limit where it exists and zero elsewhere. The preimage of the valid-pair relation under the resulting graph map would then be Borel and equal to the viable subset, a contradiction.

\subsection{A fibrewise form of the reductions}

The preceding arguments give Theorem~\ref{search}. One can sharpen the lower bound by keeping track of the topology on individual solution spaces. Give the space of real rays its subspace topology in the product of the projector spaces. Write $\mathcal R_T$ for the rays from the Cantor mark for $T$. Give the space of pairs $(T,y)$, $y\in[T]$, the subspace topology of the product of tree space and Baire space.

\begin{prop}\label{section}
There is a continuous map sending $(T,y)$ to a ray in $\mathcal R_T$ and a continuous decoding on the union of these ray spaces which recovers $y$ from that ray. Both operations are computable in the indicated presentations. For each $T$, a copy of $[T]$ is a retract of $\mathcal R_T$.
\end{prop}
\begin{proof}
For a proposed digit $n$ take $l=0$ and carry out the prescribed program. Every finite initial segment uses finitely many discrete bits of $T$ and digits of $y$. This holds also when the last displayed state is in the middle of an oracle query. The input register and the temporary real registers are continuous computable expressions in the Cantor parameter and in the bits already read. The instruction is known because the oracle bits themselves are supplied by $T$. Thus Lemma~\ref{lift} constructs the witnesses continuously, without needing to recognize a zero of an arbitrary polynomial.

Construct the lines by taking the span of the two endpoint vectors. If $M$ is the matrix formed by these columns, its projector is
\[
 M(M^{\mathsf t}M)^{-1}M^{\mathsf t}.
\]
The columns have disjoint nonzero coordinate blocks and are independent. This operation is computable, so all output coordinates are obtained continuously. Decoding uses a finite number of separated tag observations for each output digit, as in the lower bound. The composition recovers the original branch. For fixed $T$, decoding followed by the lift is the required retraction onto its image.
\end{proof}

The same construction works along a fixed dyadic input for the corresponding tree. A supplied branch gives the exact rational data for each successful computation step. The rational witness search terminates, so the lift there produces rational codes, even for a branch that is itself noncomputable, relative to that branch. In particular the two sets of oracles
\[
 \{D:D\text{ computes a branch}\}
 \]
and
\[
 \{D:D\text{ computes a real ray name}\}
\]
coincide at that mark, with the branch taken in its input tree. Requiring rational codes instead of a real ray name gives the same set. The statement concerns degrees sufficient to compute some solution. Extra information in an arbitrary choice of the spherical witnesses need not be recoverable from the decoded branch.

\begin{cor}
At a suitable mark the space of real rays is not a countable union of compact spaces.
\end{cor}
\begin{proof}
Choose the full tree. Decoding maps continuously onto $\B$. A compact subset of $\B$ has finite projection on each coordinate. Given countably many such compact sets choose the $i$th digit outside the $i$th projection of the $i$th set. This gives a point outside their union. The conclusion follows since continuous images preserve compactness.
\end{proof}

This gives a second view of the failure of the compactness argument. The ambient space of all sequences is compact in projector coordinates, yet the ray subspace over even a single starting point may map continuously onto all of Baire space.

\section{Extension ranks}\label{ranks}

We return to points at which a ray does not exist. In a tree ordered by extension, write $\rho(s)$ for the rank given by
\[
 \rho(s)=\sup\{\rho(t)+1:t\text{ a child of }s\}.
\]
This is a recursion on a well-founded relation, with the empty supremum equal to zero. Two elementary comparisons will be used. A descendant $t$ exactly $k$ levels below $s$ gives $\rho(s)\ge\rho(t)+k$. Also a map sending children to children in a second well-founded tree can only increase rank, even when it identifies different children. Both facts follow directly by induction. For the second, take the supremum of the child inequalities at each node.

\subsection{Countable bounds from finite tests}

The real tree has uncountable levels. Before computing ranks in the example we show that in much greater generality its well-founded ranks must be countable. We include the argument to justify also the computability restriction at rational points in Theorem~\ref{spectrum}.

\begin{prop}\label{bound}
Let $V$ be a fixed projective variety over $\Q$. The rank at any real starting point without a real ray is countable. At a rational point it is a computable ordinal if it is defined, whether the field for the metric is $\R$ or $\Q$.
\end{prop}

\begin{proof}
First use the real metric. For each length $n$ we have a semialgebraic test $G_n$ for a geodesic in projector coordinates, with the initial point built into the test. For convenience use variables for that point and compare it separately to a fixed fast name. Apply effective quantifier elimination once for each length as it is needed. Use disjuncts of weak and strict polynomial inequalities and equations, as in the closed choice argument. In particular a test of inequality of two numbers is split into two strict signs. For each strict constraint supply a natural number certifying a positive dyadic margin.

Construct a tree $U$ of finite records. Its level zero is empty data. At level $n>0$ write the following information.
\begin{enumerate}
\item Introduce all projector coordinates of the newly appended vertex and joining line. At level one introduce the starting vertex as well.
\item Supply a disjunct and all margins for the length-$n$ test. Retain previous choices permanently.
\item Give rational approximations to every coordinate so far, at precision $2^{-n}$. Require them to belong to $[-2,2]$, and require successive approximations of any old coordinate to differ by at most $2^{-n}+2^{-n+1}$.
\end{enumerate}
For each coordinate intersect all the closed intervals supplied so far, using the indicated error radii. Require nonempty intersections. For the initial point also require compatibility with the fixed input intervals through stage $n$. Evaluate the finitely many recorded constraints by rational interval arithmetic on these boxes. Reject when the range excludes the required value or lies wholly on the forbidden side of a bound. Perform the checks at every earlier level as well. These are finite tests. The resulting tree on integers, coding one record by one integer, is recursive relative to the chosen input name.

An infinite path would give limiting projectors because the coordinate intervals are nested and shrink to zero. Interval ranges for a fixed polynomial shrink to its value as the input intervals shrink. Each recorded constraint therefore holds in the limit, including the dyadic margins. This yields a ray. Thus $U$ is well-founded.

There is a level-preserving tree map from the actual finite geodesics into $U$. Choose the approximations by a fixed rounding rule on each actual coordinate. For each initial segment choose the first true disjunct and the first adequate margins in a fixed enumeration, independently of any later extensions. These choices need not be computable. They give consistent records under restriction to an earlier level, and interval arithmetic never rejects a true constraint on a box containing the true coordinates. The comparison of ranks gives the required bound by the root rank of $U$.

For the rational metric with a rational basepoint, use exact rational coordinates and no approximation. A finite list of purported vertices can be tested for membership, distinctness and consecutive incidence. At level $n$ forbid all shorter chains with witness codes at most $n$ between every recorded pair, including the earlier pairs, checking the prior truncations too. An infinite path passes all shortcut tests eventually. Actual geodesics map to records by canonical codes for their rational points. Again a recursive well-founded tree bounds the rank.

Finally, a well-founded tree on integers has a well-order in which proper extensions precede their prefixes and incomparable strings are ordered by the first differing digit. To check well-ordering, in any nonempty subset begin at the root and descend to the least child having a descendant in the subset, counting the child itself, whenever possible. An infinite such descent is impossible. The stopping node belongs to the subset and is its least element. The position of each node in this order dominates its rank by induction. The order is countable, and for a recursive tree it is computably presented on a recursive domain. Every smaller ordinal is computable as the order type of an initial segment cut at a fixed element. These observations give both conclusions.
\end{proof}

The finite records in this proof need only overestimate the available extensions. They can survive for a long time after recording an impossible choice of margin. For that reason the comparison gives no equality of ranks. The exact calculation below uses the geometry of the constructed components instead.

\subsection{From transitions to ranks}

Every actual child now occurs by paths of unbounded finite lengths, as $l$ varies. For fixed $r$ the path until the next choice or termination has fixed finite length after omission of the stationary loop. There are also unsuccessful choices with unbounded finite lengths, for example $r=3/2^{j+2}$ for $j\ge0$. These facts hold over either field for the dyadic inputs.

\section{Exact rank at each choice}

Assume that the input tree $T$ is well-founded. Denote the ordinary rank of a node $\sigma$ in $T$ by $\alpha(\sigma)$. Consider a geodesic segment that has followed the computation from the initial state to a choice representing $\sigma$. Its extension rank is
\[
 R(\sigma)=\omega\cdot(1+\alpha(\sigma)).
\]
Here sums and products are ordinal, with the indicated order of factors. The value is independent of the witnesses along the segment and of the earlier ignored integers.

To see this, first observe that there is no ray. A geodesic can only pass from state to state along a simple path in the rooted computation tree. A step ending at an interior point of a line cannot continue, since the only available line would give a shortcut. The same obstruction bounds the effects of leaves, parallel copies of an edge and the circuits of stationary loops. In particular, an infinite geodesic would reach infinitely many successive choices and yield a branch of $T$.

Now fix a reached choice. For a given actual next child $\tau$ every traversal to it gives a geodesic extension. Its length in lines is four times the number of machine transitions, and these lengths are unbounded for each $\tau$. For each particular first line toward validation, however, the witness fixes $r$. Until the next choice there is only a bounded number of steps, since the computation at this value is deterministic. The possible endpoints on the first line other than its opposite vertex cannot continue. From any intermediate state, traversing a parallel copy backwards cannot lead to a new state along a geodesic, and leaving for a leaf or a stationary circuit contributes at most a bounded terminal detour. Thus for a fixed first line, either all continuations have bounded finite length, or the rank after one step is bounded by the rank at the corresponding child plus a finite number. This last assertion follows by backwards induction along the finite deterministic computation, with the same finite bound for all copies of each transition.

Unbounded unsuccessful validations contribute supremum $\omega$. Induction on the tree, using both bounds, gives
\[
 R(\sigma)=\sup\left(\{\omega\}\cup
 \{R(\tau)+\omega:\tau\text{ an immediate child of }\sigma\}\right).
\]
This yields the formula by continuity in the right argument of ordinal addition and multiplication. A leaf gives $\omega$, rank one gives $\omega\cdot2$, and rank $\omega$ gives $\omega^2$.

Every countable ordinal $\alpha$ occurs at the root of the tree of finite strictly descending strings in a well-order of type $\alpha$, including the empty root. Every countable nonzero limit ordinal is $\omega\cdot\beta$ for some nonzero countable $\beta$. Write $\beta=1+\alpha$, using $\alpha=\beta$ when $\beta$ is infinite. Coding the descending tree by Cantor bits proves the first assertion.

For computable ordinals use computable well-orders. The smaller ordinals needed above are computable as initial segments, or are the given ordinal itself. Replace the computable descending-string tree by a primitive recursive tree of identical rank. With each digit include the exact halting time of the decider accepting the underlying prefix. Bounded simulation checks the time and its minimality primitively recursively. Each successful extension has exactly one valid time, so forgetting times gives a tree isomorphism. The resulting index gives a dyadic mark. Over both fields the recursion is identical, since all choices reaching another choice state are rational and the arbitrarily long unsuccessful choices can also be rational.

\subsection{Justifying the ordinal arithmetic}

Write $H(\alpha)=\omega\cdot(1+\alpha)$. This function has $H(0)=\omega$ and satisfies
\[
 H(\gamma+1)=H(\gamma)+\omega.
\]
For a nonzero limit $\delta$ it has $H(\delta)=\sup_{\gamma<\delta}H(\gamma)$ by continuity on the right. At a node of positive rank $\alpha$ the ordinals $\alpha(\tau)+1$ of the children have supremum $\alpha$. If $\alpha$ is a successor, this supremum must be attained. Otherwise the child successors are cofinal. Thus in either case the displayed recursion for $R$ gives exactly $H(\alpha)$. The order $1+\alpha$ matters. Appending the one on the other side would give an incorrect extra copy of $\omega$ at a limit.

Here is a more explicit version of the bound implicit in that recursion. Fix an arrival at a choice and a first line from it. If the first line belongs to the incoming bundle, going back to the previous state is impossible along a geodesic from the root. Any incomplete reverse traversal has bounded length. A stationary circuit can be used for at most four steps. A point strictly between the endpoints of any joining line is terminal. For a forward first line the full witness determines the selected $r$. Say the deterministic continuation to the next choice or halt has $q$ transitions including entry into validation. At every intermediate state the only possible excursions leave by a leaf, a loop or a reverse copy of the path just used. None can proceed to another state without shortening the segment or repeating a point. They add at most four steps. Thus for a failure the remaining depth is at most $4q+4$.

For a success ending at a child of rank $R(\tau)$, give the reached child that ordinal as a bound and propagate backwards one level at a time. Branching among witnesses for a fixed instruction leaves the same bound on every copy. A terminal excursion costs at most four, already dominated by the infinite child rank. Hence $R(\tau)+4q+4$ is a uniform upper bound for that fixed first line. Taking the supremum over first lines for the child gives at most $R(\tau)+\omega$, and the unbounded lengths of successful traversals give the reverse inequality. This also proves the claimed independence from earlier witnesses and earlier ignored integers by well-founded induction, since each occurrence has the same set of underlying children.

\begin{ex}
Take a tree whose root has one child for each $j$ and below that child a chain of length $j$. The root has rank $\omega$ and admits no branch. At the marked point the resulting rank is $\omega^2$. The finite delays on the way to a fixed child have supremum $\omega$, but taking the supremum over children does not attach one final $\omega$ beyond $\omega^2$. By comparison, adjoining a single new parent above this tree produces $\omega^2+\omega$ after the same construction. An ordinary deterministic prefix in the geometric graph will instead produce finite increments.
\end{ex}

\section{Finite increments}

Recall the disjoint copy with its deterministic delay in Section~\ref{actual}. After the fresh entry step take $d=2^{-m}$ and double until one is reached, recording ordinary history at each step. The guards are $0\le d\le1/2$ for doubling and $d=1$ for transfer. At transfer clear the known value and enter the first choice of this copy. There are no edges into the delay initialization tag. Both copies are implemented in the same quartic.

Let $\lambda$ be the desired nonzero limit part and choose the input giving first-choice rank $\lambda$ as above. Let $k\ge0$ be the desired finite increment. Take $m$ large enough that the deterministic prefix contains at least $k$ lines. Choose one path for each prefix transition and start at the vertex exactly $k$ lines before the first choice, allowing any of the three intermediate vertices of a four-edge path. For a computable ordinal all these vertices may be chosen rational.

The distance to that choice vertex is exactly $k$. Indeed the prefix is a string of four-edge bundles in series and any detour from an intermediate vertex back to the earlier endpoint cannot shorten its remaining part. Any geodesic missing the first choice has length bounded in terms of the finite prefix, since leaving the prefix for a leaf or a line interior ends the path. A geodesic reaching the choice does so at exactly depth $k$, and the extension rank there is $\lambda$. The forward possibilities are unchanged and going back into a different copy of a prefix edge adds at most bounded finite detours. Thus the root rank is $\lambda+k$, by taking the successor operation back along the $k$ steps. This realizes every countably infinite ordinal and proves the simultaneous rational statement.

\subsection{Scope of the spectrum}

For clarity, any infinite ordinal $\xi$ has a unique decomposition $\lambda+k$ where $\lambda$ is a nonzero limit ordinal and $k<\omega$. Indeed the process of taking predecessors while an ordinal is a successor cannot yield an infinite descending sequence. Ordinal division by $\omega$ gives $\lambda=\omega\cdot\beta$, since the finite remainder must vanish. If $\lambda$ is computable then so is $\beta$, being at most $\lambda$. The same observation applies to the $\alpha$ with $1+\alpha=\beta$. This is an existence assertion about presentations of individual ordinals, with no requirement to decide well-foundedness from a purported index.

To see directly that the finite increments exhaust the asserted possibilities, fix one of the chosen starting vertices $x$ at distance $k$ from the first choice $c$. Any geodesic through $c$ must reach it at exactly depth $k$. The segment from $x$ to $c$ extends by every forward geodesic through completed state transitions, since the prefix and the forward part meet only at $c$. In particular all the lower bounds in the choice recursion still hold. Any initial backward exit from $c$ into the prefix has a uniform finite bound because the prefix has finitely many stages. A geodesic through these stages cannot visit a stage endpoint twice, and at each stage it can traverse at most two partial copies in addition to a completed crossing. The same bound applies to all geodesics from $x$ avoiding $c$, increasing it by a fixed constant for a possible terminal point on a line. Thus at depth $k$ every extension rank is at most $\lambda$, with equality attained. Successive suprema back through the $k$ levels give exactly $\lambda+k$. This finishes Theorem~\ref{spectrum}.

\paragraph{Verification and disclosure.}
OpenAI Codex assisted in developing and checking the arguments and generated the manuscript from prior mathematical work. The proofs are written arguments. The construction specifies the equations algorithmically and does not expand a universal interpreter into a numerical coefficient list. No independent human review or formal verification is claimed.

\end{document}